\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\BB}{\mathcal B}
\allowdisplaybreaks[1]
\title[Multiplier transfer and exact denominators]{Multiplier transfer and exact denominators for cubic and quartic factorial sums}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Multiplier transfer and exact denominators for cubic and quartic factorial sums},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newcommand{\AAp}{\mathcal A}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\sq}{\mathbb Q_p}
\begin{document}
\begin{abstract}
We give a transfer theorem for the normalized difference of two
truncations with lengths $pn$ and $n$. For five cubic and quartic
parameters the residue is independent of $n$, even at carries in the
factorial quotient. We use the digit and crystalline comparison of
earlier preprints, extending the estimates to the small primes needed
here. A separate digit argument gives exact reduced denominators
for four sequences of Z.-W. Sun. At base $-27$ we evaluate a complete
period of a polynomial Wilf--Zeilberger difference. Together with the
transfer theorem this gives Sun's Bernoulli congruence for every $n$.
At base $-192$ we cancel the third derivatives of three modular errors.
Two companion periods then give the fourth digit for every multiplier.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
The denominator questions in Z.-W. Sun's collection
\cite[Nos.~23--27]{sun} concern the same factorial ratios as several
prime-length supercongruences. A passage from length $p$ to length
$pn$ must account for every extra factor of $p$ in the normalizing
factorial. We use the digit transfer of \cite{digit}, the affine
comparison of \cite{blocks} and the work with Men\dj u\v{s}i\'c
\cite[\S\S12,28]{periods}. The last paper treats eleven sextic
parameters in its Theorem~28.1 and proves the denominator statement
in Sun 25(iv) separately. We treat cubic and quartic ratios. Our
transfer retains a residue after division by the entire endpoint
factor. The arguments using crystalline comparison depend on the
cited preprint results. We specify their precise roles and treat the
small primes separately.

\subsection*{Main results}
Set
\[
 g_3(k)=\binom{2k}k^2\binom{3k}k,\qquad
 g_4(k)=\frac{(4k)!}{k!^4},\qquad N_3=108,\qquad N_4=256 .
\]
In each row of Table~\ref{tab} put $N=N_d$, $w=1/b$, $z=Nw$,
$f(x)=Ax+C$, and
\[
 S(n)=\sum_{k=0}^{n-1} f(k)g_d(k)w^k,\qquad
 \chi=\left(\frac{s}{p}\right).
\]
The integer $m$ will be the degree of an endomorphism.
\begin{table}[ht]
\centering\small
\caption{The parameters and the primes $p\ge5$ dividing $b-N$.}\label{tab}
\begin{tabular}{r|rrrrrr|c}
 & $d$& $b$&$A$&$C$&$m$&$s$& Branch primes\\ \hline
1&3&$-192$&5&1&3&$-3$&5\\
2&4&$-1024$&20&3&5&$-1$&5\\
3&4&$-12288$&28&3&9&$-3$&7\\
4&4&20736&10&1&10&$-2$&5\\
5&3&$-27$&15&4&15&$-3$&5
\end{tabular}
\end{table}

\begin{introtheorem}[Uniform multiplier]\label{A}
For any row in Table~\ref{tab}, any prime $p\ge5$ with $p\nmid b$
and every integer $n\ge1$,
\[
 R(n)=\frac{b^n\{S(pn)-\chi pS(n)\}}{(pn)^3g_d(n)}
 \in\Zp,\qquad R(n)\equiv R(1)\pmod p .
\]
For row 2 we have in addition
\[
 S(3n)+3S(n)\in 3n^3 g_4(n)\mathbb Z_3\qquad(n\ge1).
\]
\end{introtheorem}
See \hyperref[endpoint]{Section~\ref*{endpoint}} for the conclusion.
Every listed base is a unit at every prime $p>3$.

For the first four rows put $B_n=\binom{2n}n$, $\lambda=d-2$, and
\[
 D_n=\frac{b^{n-1}S(n)}{\lambda n(2n+1)B_n}.
\]
\begin{introtheorem}[Exact denominators]\label{B}
For every integer $n\ge2$ the following hold.
In rows 2 and 3,
\[
 (-1)^{n-1}D_n\in\mathbb Z_{>0}.
\]
In rows 1 and 4 the positive reduced denominator is
\[
 \operatorname{den}(D_n)=
 \begin{cases}3&\text{if }2n+1\text{ is a power of }3,\\
 1&\text{otherwise}.\end{cases}
\]
\end{introtheorem}
This is Sun 24(iii) and 25(i)--(iii). Its proof in
\hyperref[den]{Section~\ref*{den}} uses only valuation bounds on the
difference in Theorem~\ref{A}. We identify the earlier result giving
25(iv) in that section.

Use Euler numbers $E_j$ defined by $\operatorname{sech}(t)
=\sum_{j\ge0}E_jt^j/j!$ and Bernoulli polynomials
$\mathcal B_j(X)$ defined by $t\exp(Xt)/(\exp(t)-1)
=\sum_{j\ge0}\mathcal B_j(X)t^j/j!$.
\begin{introcorollary}[Two fourth digits]\label{C}
Let $p>3$ be prime. For all $n\ge1$ in row 2 one has
\[
 R(n)/b\equiv E_{p-3}/8\pmod p.
\]
In row 5, for all $n\ge1$,
\[
 R(n)\equiv-3\mathcal B_{p-2}(1/3)\pmod p.
\]
\end{introcorollary}
The proof in \hyperref[applications]{Section~\ref*{applications}}
uses the prime-length formula of Mao and Wen
\cite[Theorem~1.2 and Remark~1.3]{mao} at $-1024$.
The second assertion is Sun 27(ii), \cite[(2.28)]{sun}.
For this base Kh.~Hessami Pilehrood and T.~Hessami Pilehrood
\cite[Theorem~7, (52)--(54)]{hp} proved the prime-length congruence
modulo $p^2$ using a dual Wilf--Zeilberger pair. The corresponding
preprint result is their Theorem~9. We use the pair to evaluate
a full period modulo $p^4$ in
\hyperref[prime]{Section~\ref*{prime}}. We make no priority claim
for the prime evaluations.

\begin{introcorollary}[Sun 24(ii)]\label{D24}
In row 1 of Table~\ref{tab}, for every prime $p>3$ and every $n\ge1$,
\[
 R(n)\equiv-\frac{40}{9}\mathcal B_{p-2}(1/3)\pmod p.
\]
\end{introcorollary}
Section~\ref{companions24} proves Corollary~\ref{D24} by combining two companion periods from \cite[Theorem~17.1]{periods} with Theorem~\ref{A}. The unweighted part 24(i) was proved by Wang and Sun \cite[Corollary~1.1]{WS24}. Together with the denominator in Theorem~\ref{B} this accounts for all three parts of Conjecture~24.

\section{Proof strategy and dependencies}
The operator calculation reduces a summation to an endpoint.
A complex multiplication endomorphism gives a distinguished line in
a symmetric square. At a regular parameter the determinant fixes the
sign. At a branch prime the comparison is made against two even
solutions, then a bounded calculation fixes the scalar.
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=2pt,inner sep=4pt,text width=35mm},
main/.style={box,thick,fill=gray!10},ext/.style={box,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]},semithick}]
\node[ext] (in) at (0,0) {Transfer\\\cite{digit,blocks}};
\node[ext] (cm) at (5,0) {Quotient and disc\\\cite{periods,velu}};
\node[box] (dig) at (0,-1.6) {Lemmas~\ref{digits}, \ref{comparison}\\Digit estimates};
\node[box] (alg) at (5,-1.6) {Lemma~\ref{mixed}\\Mixed line};
\node[box] (reg) at (0,-3.6) {Proposition~\ref{reg}\\Regular reduction};
\node[box] (bra) at (5,-3.6) {Lemmas~\ref{disc}, \ref{cert}\\Branch reduction};
\node[main] (end) at (2.5,-5.3) {Theorem~\ref{A}\\Section~\ref{endpoint}};
\node[main] (den) at (0,-7) {Theorem~\ref{B}\\Section~\ref{den}};
\node[main] (ap) at (5,-7) {Corollary~\ref{C}\\Section~\ref{applications}};
\node[ext] (mao) at (9.5,-7) {Base $-1024$\\\cite{mao}};
\node[ext] (hp) at (9.5,-3.6) {Dual pair\\\cite{hp}};
\node[box] (prime) at (9.5,-5.3) {Base $-27$\\Proposition~\ref{primevalue}};
\node[ext] (co) at (0,-8.7) {Companion periods\\\cite[Theorem~17.1]{periods}};
\node[main] (D24) at (5,-8.7) {Corollary~\ref{D24}\\Section~\ref{companions24}};
\draw[arr] (co)--(D24);
\draw[arr] (end.south)--(2.5,-8.04)-|(D24.north);
\draw[arr] (hp)--(prime);
\draw[arr] (prime.south west)--(ap.north east);
\draw[arr] (in)--(dig);\draw[arr] (cm)--(alg);
\draw[arr] (dig)--(reg);\draw[arr] (alg)--(bra);
\draw[arr] (dig.south east)--(bra.north west);
\draw[arr] (alg.south west)--(reg.north east);
\draw[arr] (reg)--(end);\draw[arr] (bra)--(end);
\draw[arr] (end)--(den);\draw[arr] (end)--(ap);\draw[arr] (mao)--(ap);
\end{tikzpicture}
\end{center}
Dashed boxes are external inputs. Thin boxes are intermediate
calculations and heavy boxes are the main results. Both reductions
use both lemmas on the preceding level. The disc argument also uses
the comparison in \cite[Lemma~28.2]{periods} as a model.

\section{The digit quotient and its comparison}\label{digitssec}
Let $\AAp=\Zp\langle x\rangle$ be the ring of restricted power
series with the Gauss norm. In a fixed signature set
\[
 H(x)=(x+1/2)(x+1/d)(x+1-1/d),\quad
 K_aQ=x^3Q(x)-NaH(x)Q(x+1).
\]
The basic identity is $(k+1)^3g_d(k+1)=NH(k)g_d(k)$.
Define $\Phi_i(j)=g_d(pj+i)/g_d(j)$ at nonnegative integers and put
\[
 T_wF=\sum_{i=0}^{p-1}w^i\Phi_i(x)F(px+i).
\]
Continuity will make the interpolants $\Phi_i$ unique.

\begin{lemma}\label{digits}
For $p\ge5$ and both signatures the interpolants lie in $\AAp$,
with
\[
 \Phi_0\in1+p^3x\AAp,\qquad
 v_p([x^j]\Phi_0)\ge j/2,\qquad
 [x^j](\Phi_i/\Phi_0)\in p^j\Zp .
\]
For $p=3$ and $d=4$ replace $p^3$ by $3$ and $j/2$ by $j/8$.
\end{lemma}
\begin{proof}
We detail the small-prime estimates in the construction of
\cite[Lemma~2.2, Corollary~2.5 and Lemma~A.2]{digit}.
The factorial exponents $e_l$ are $(e_2,e_3,e_1)=(1,1,-5)$
or $(e_4,e_1)=(1,-4)$. They satisfy $\sum l e_l=0$.
For $s\ge1$ put $\Sigma_s=\sum_{a=1}^{p-1}a^{-s}$ and
$\Pi_s(M)=\sum_{j=0}^{M-1}j^s$ as a polynomial. Removing multiples
of $p$ and expanding the product over the remaining blocks gives
\[
 \log\Phi_0(x)=\sum_{s\ge1}
 \frac{(-1)^{s+1}p^s\Sigma_s}{s}\sum_l e_l\Pi_s(lx).
\]
The constant products $(p-1)!$ cancel by balance. In the falling
factorial basis $\Pi_s$ has denominators dividing
$\operatorname{lcm}(1,\dots,s+1)$, by discrete antidifferentiation.
Thus the term has degree at most $s+1$ and coefficient valuations
at least $b_s=s+v_p(\Sigma_s)-v_p(s)-\lfloor\log_p(s+1)\rfloor$.

For $p\ge5$, $\Sigma_1$ is divisible by $p^2$ by pairing $a,p-a$
and using $\Sigma_2\equiv0\bmod p$. For $p-1\nmid s$ the usual
multiplicative permutation gives $\Sigma_s\equiv0\bmod p$.
For $s=1,\ldots,9$ at $p=5$ these estimates give respectively
$3,3,4,3,4,6,7,7,9$ as lower bounds. For $p\ge7$ the same
inequalities $b_s\ge3$ and $b_s\ge(s+1)/2+1/4$ follow at
$s=1,\ldots,7$ by direct substitution and for $s\ge8$ from
$b_s\ge s-s/7-(s+1)/7$. At 5 and $s\ge10$ the corresponding
bound is $(3s-1)/5$. For $p=3$ we have
$b_s\ge(s+1)/8+1/2$ by inspection through 5 and then by
$s-2\log_3(s+1)$. All terms have positive integral valuation and
zero constant term. In the exponential the loss in a product of $k$
terms is $v_p(k!)\le(k-1)/(p-1)$, proving the assertions for
$\Phi_0$ and convergence. On integer inputs the original product
is in $1+p\Zp$, so taking the exponential recovers that product.

For $\Phi_i/\Phi_0$ the remaining factors are exactly
$\prod_l\prod_{a=1}^{li}(plx+a)^{e_l}$. Denominator indices are
all below $p$. Each numerator multiple of $p$ contributes an
overall $p$ and leaves an integral linear factor. Each other
factor or reciprocal has its coefficient of degree $j$ divisible
by $p^j$. This proves the last bound.
\end{proof}

For a unit $a$ with $1-Na$ a unit, descending division by $K_a$
on polynomials uses the leading coefficient $1-Na$ in degree
three above the input. The quotient and the remainder of degree
less than three are contractions and extend by completion.
Uniqueness follows by dividing $K_aQ$ by continuity from polynomial
inputs. Let $F(w)$ have rows the remainders of $T_wx^i$ at $w^p$
for $0\le i\le2$. This is the matrix of induced transfer, since
\[
 T_w K_wQ=p^3 K_{w^p}\big(\Phi_0(x)Q(px)\big)
\]
by consecutive cancellation in the digit sum. For $u/v\in1+p\Zp$
multiplication by $(u/v)^x=\exp(x\log(u/v))$ carries the quotient
at $u$ to the quotient at $v$, by direct substitution in $K$.
Explicitly,
$(u/v)^xK_u Q=K_v((u/v)^xQ)$, and multiplication by the
reciprocal gives the inverse. This transport agrees with the
Taylor isomorphism below. Indeed the row for $x^{r+j}$ is the
$j$th covariant logarithmic derivative of the row for $x^r$,
by the reduction recurrence in the proof of Lemma~\ref{comparison}.
Putting the factor $\log(u/v)^j/j!$ on these rows gives the
series for $(u/v)^x x^r$. It converges in the regular quotient
since the monomial rows are integral and $p$ is odd.
Denote its row matrix by $P(u,v)$, and put
$F_{\cl}(w)=F(w)P(w^p,w)$. We use the following geometric input.

\begin{lemma}[Comparison used here]\label{comparison}
Let $p,d$ be as in Lemma~\ref{digits} and $z=4\tau(1-\tau)=Nw$.
On the line with the residue discs of $0,1,1/2,\infty$ removed,
take the elliptic curves
\[
 \begin{array}{ll}
 d=3:&Y^2=X^3+(X+\tau/27)^2/4,\\
 d=4:&Y^2=X^3+X^2+\tau X/4 .
 \end{array}
\]
With $\eta=dX/Y$, $\theta=z\,d/dz$, the cyclic frame is
$e_i=\nabla_\theta^i(\eta^2)$, $0\le i\le2$, on the symmetric
square of first de Rham cohomology. The matrix $F(w)$ is a scalar
$c$ times the inverse geometric Frobenius in that frame with lift
$w\mapsto w^p$, and
\[
 c^6=p^{12},\qquad
 (\det F(w))^2=p^6\left(\frac{1-Nw^p}{1-Nw}\right)^3.
\]
For regular rational units $w$, the closed matrix represents the
same comparison with the source transported to the conjugate fibre.
An affine eigenrow $(C,A,0)$ with $A\ne0$ has eigenvalue $\pm p$.
\end{lemma}
\begin{proof}
The proof follows \cite[Lemmas 6.1, 6.3, 6.4, 8.1 and 8.6]{digit}
and \cite[Proposition~5.1]{blocks}. We include the normalization
and specialization, since the small primes here extend beyond the
range of \cite[Lemma~A.3]{digit}. Put $c_d=(d-1)/d^2$.
The calculation of \cite[Lemma~6.3]{digit} is an identity over
$\mathbb Q(\tau)$. It gives
\[
 \left(\tau(1-\tau)\nabla_{\partial_\tau}^2+
 (1-2\tau)\nabla_{\partial_\tau}-c_d\right)\eta=0,\qquad
 \nabla_\theta^2\eta=\frac{z}{1-z}
  \left(\tfrac12\nabla_\theta\eta+\tfrac{c_d}4\eta\right).
\]
Indeed $\theta=\tau(1-\tau)(1-2\tau)^{-1}\partial_\tau$.
Differentiating the square and using this equation gives the
companion matrix $M(z)$ of $\theta^3-zH(\theta)$ in the frame
of the statement. The Wronskian of the two Gauss solutions is
a nonzero constant times $(\tau(1-\tau))^{-1}$. Cyclicity
on the stated locus also follows directly from the coefficient
of $x\eta$ in Section~\ref{algebra}, which equals $3/t$ in
signature three and is nonzero in signature four. All these
computations are after inverting $p$, including at $p=3$.
In the remainder recurrence the row for $x^{j+1}$ is obtained
by applying $\theta$ to the row for $x^j$ and adding the product
of that row with the companion matrix of
$\theta^3-zH(\theta)$. This follows by differentiating the
reduction relation and using $(x+\theta)K_wQ=K_w((x+\theta)Q)$.
The common denominator of the $j$th row divides $(1-Nw)^j$
and its numerator has degree at most $j$ with integral coefficients.
On $|w|_p\le p^\epsilon$, $|1-Nw|_p\ge p^{-\epsilon}$
with $0<2p\epsilon<1/8$, the difference $1-Nw^p-(1-Nw)^p$
has norm at most $p^{-1+p\epsilon}$. Hence $|1-Nw^p|_p
\ge p^{-p\epsilon}$. The row for $x^j$ at $w^p$ has norm at
most $p^{2pj\epsilon}$. By Lemma~\ref{digits} the $j$th
contribution to the transfer has norm at most
$p^{(p-1)\epsilon-(1/8-2p\epsilon)j}$, proving uniform
convergence on this strict neighborhood. The rule
$(\theta+px)T_w U=T_w((\theta+x)U)$ gives horizontality,
$\theta F=M(z)F-pF M(Nw^p)$. The
trace of the companion matrix is $3z/(2(1-z))$. Integrating the
trace equation and using the triangular value at zero, of diagonal
$1,p,p^2$, gives the determinant identity.
The Gram calculation in the same lemma uses the reflection of the
logarithm of the zero digit. This follows here since the block
polynomial $\prod_{a=1}^{p-1}(py+a)$ is unchanged under
$y\mapsto-1-y$. Its normalized logarithm sums to an odd function
of the block length, also at $3$ by Lemma~\ref{digits}.
More precisely, if $L(x)$ is the sum of that logarithm over
$x$ blocks, its difference is the block logarithm. Summing
from $-n$ to $-1$ gives $L(-n)=-L(n)$, which extends to
restricted series by uniqueness. Thus $\Phi_0(x)\Phi_0(-x)=1$.
Write $u=[x]\Phi_0$, $v=[x^2]\Phi_0$, so $2v=u^2$. With
\[
 \Gamma(z)=\begin{pmatrix}
 -c_d z&-z/2&1-z\\-z/2&z-1&0\\1-z&0&0
 \end{pmatrix},\qquad F(0)=\begin{pmatrix}
 1&u&v\\0&p&pu\\0&0&p^2
 \end{pmatrix},
\]
direct multiplication gives $\theta\Gamma+M^{\rm t}\Gamma+
\Gamma M=0$ and $F(0)^{\rm t}\Gamma(0)F(0)=p^2\Gamma(0)$.
The difference $D=F^{\rm t}\Gamma(z)F-p^2\Gamma(Nw^p)$
therefore satisfies $\theta D=-p(M(Nw^p)^{\rm t}D+D M(Nw^p))$.
A first nonzero Taylor coefficient in positive degree $j$ is
impossible, since the coefficient equation is $j$ times the
identity plus a nilpotent operator. This proves the identity
throughout the connected domain. Transport preserves the form
by the same differential equation. In its inverse form the
squared length of $(C,A,0)$ is $-A^2/(1-z)$ and the multiplier
is $p^2$, giving the asserted eigenvalue restriction.

For the geometric comparison the discriminants of the long
models are respectively $\tau^3(1-\tau)/27^3$ and
$\tau^2(1-\tau)$, units on the stated domain. We use the smooth
proper direct image and base change of \cite[Theorems 3.1.1 and
3.1.2]{etesse} as in \cite[\S6.3]{digit}. In detail, each smooth projective
Weierstrass equation lifts over the open affine base inverting
$\tau(1-\tau)$, so the relative first cohomology with constant
coefficients has overconvergent Frobenius and commutes with
passage to closed fibres. After deleting the disc of $1/2$, the
lift $\tau^\sharp$ given by
\[
 1-2\tau^\sharp=(1-2\tau)^p
 \left(\frac{1-Nw^p}{(1-Nw)^p}\right)^{1/2}
\]
exists by the preceding norm estimate, with root congruent to
one. It reduces to $\tau^p$ and covers $w^p$. The inverse
symmetric square of geometric Frobenius in the cyclic frame
satisfies precisely the displayed equation for $F$. Equivalently,
the inverse of $F$ and the geometric map are two ordinary
Frobenius intertwiners in the same direction. The determinant
identity ensures invertibility. The hypergeometric
intertwiner uniqueness argument of \cite[Lemma~2.3.6 and
Remark~2.3.7]{kedlaya} applies with distinct punctures and exponent
denominators dividing $d$, prime to $p$. Indeed the two unipotent
local monodromies of the Gauss system at zero and one are nontrivial
by the simple poles of the Wronskian. Their invariant lines differ
since their product has no eigenvalue one at infinity. Their
Zariski closure contains the two opposite unipotent subgroups,
hence the symmetric square is absolutely irreducible.
Any proper rational differential submodule after extending
constants would descend to a finitely generated characteristic-zero
field and hence give one over $\mathbb C$, contradicting the
monodromy computation. The convergent Taylor isomorphism
trivializes the connection on a good open unit disc and permits
transport of intertwiners to the standard lift and back. At $3$
one takes such a disc over the unramified quadratic extension:
all four rational residue points are deleted, but every point
of $\mathbb F_9\setminus\mathbb F_3$ gives a good disc. Disc
triviality and the generic radius condition in the proof of
\cite[Lemma~2.3.6]{kedlaya} may be tested after this isometric
extension, since Taylor coefficient norms are unchanged. The
unique scalar descends, as the two maps are defined over $\sq$
and have equal Galois conjugates. This proves projective
comparison with a constant in $\sq^\times$.
There exists a nonzero Teichm\"uller unit $a$ with $Na\not\equiv1$
even at $3$. The associated $\tau$ has residue degree at most two.
The lift above takes that point
to its arithmetic conjugate, since $a^p=a$ and its two possible
sheets have distinct reductions. The two digit matrices are
therefore both $F(a)$. Two Frobenius steps on first cohomology
have determinant $p^2$ by cup product and the action on degree two,
hence determinant $p^6$ on the symmetric square. Taking determinants
gives $p^6=\det(F(a))^2=c^6p^{-6}$. At any other regular
rational unit, $P(w^p,w)$ identifies the lifted sheet with the
unique sheet over $w$ in the same residue disc. This sheet is the
arithmetic conjugate, which proves the asserted specialization.
\end{proof}

\section{Algebraic certificates for the mixed line}\label{algebra}
\begin{lemma}\label{mixed}
Put $t^2=1-z$, $\tau=(1-t)/2$, and $\alpha^2=-m$.
Take the negative root $t=-5/4$ in row 1 and the positive real
or positive imaginary square root elsewhere. For each row there
is an endomorphism defined over $\mathbb Q(t,\alpha)$ with
eigenvectors $\eta$ and
$\nu=\nabla_\theta\eta+C\eta/(2A)$, of eigenvalues $\alpha$ and
$-\alpha$ respectively. In particular
\[
 f(\nabla_\theta)\eta^2=2A\eta\nu .
\]
\end{lemma}
\begin{proof}
After translation the curves of Lemma~\ref{comparison} have
short equations $Y^2=x^3+Px+Z$ with
\[
 (P,Z)=
 \begin{cases}
 (\tau/54-1/48,\ \tau^2/2916-\tau/648+1/864)&d=3,\\
 (\tau/4-1/3,\ 2/27-\tau/12)&d=4.
 \end{cases}
\]
Here $\theta\tau=\tau(1-\tau)/t$. Write
$\Delta=4P^3+27Z^2$. In cohomology one has
$\nabla_\theta\eta=(u+vx)\eta$ where
\[
 u=-\frac{2P^2\theta P+9Z\theta Z}{2\Delta},\qquad
 v=\frac{9Z\theta P-6P\theta Z}{2\Delta}.
\]
Indeed, subtract $(u+vx)\eta$ from
$-(x\theta P+\theta Z)dx/(2Y^3)$ and equate the difference to
$d((a+bx+cx^2)/Y)$ for three unknowns. After clearing $2Y^3$,
the coefficients of degrees four through two determine
$a,b,c$. The three high coefficients on the right are
$c,-b,3Pc-3a$ and on the left $-2v,-2u,-2Pv$.
Thus $c=-2v$, $b=2u$ and $a=(3Pc+2Pv)/3$. The last two equations reduce to
$4Pu-6Zv=-\theta P$ and $6Zu+4P^2v/3=-\theta Z$.

We use the normalized quotient calculation of
\cite[\S12.2, (M2)]{periods}. Here are finite certificates and
instructions to reconstruct them. Find monic polynomials $U,B$
in $\mathbb Q(t)[x]$ of degrees $m,m-1$ with $X=U/B=x+O(x^{-1})$.
The tests are $\gcd(U,B)=1$ and
\begin{equation}\label{map}
 (x^3+Px+Z)(U'B-UB')^2=B(U^3+m^2PUB^2-m^3ZB^3).
\end{equation}
For exact rational reconstruction in the field, start with
$h_0=1$, $h_1=0$ and, in increasing order for $2\le j<2m$, put
\[
 h_j=\frac{[q^j]\{(1+Pq^2+Zq^3)(h-qh')^2-h^3-m^2Pq^2h
                        +m^3Zq^3\}}{2j+1},
 \qquad h=\sum_{i<j}h_iq^i .
\]
This cancels the new coefficient since the derivative of the
coefficient with respect to $h_j$ is $-(2j+1)$.
Solve $\sum_{i=1}^{m-1}b_i h_{j-i}=-h_j$ for $m<j<2m$
by ordinary elimination, taking $b_0=1$. Reverse
$\sum_{i=0}^{m-1}b_i q^i$ to obtain $B$, and reverse its
product with the full $h$ truncated at degree $m$ to obtain $U$.
One checks \eqref{map} coefficientwise through degree $4m-1$
and coprimality by Euclidean division. All five tests give zero
residual and monic gcd one. The following smaller data give
intermediate checks. Here $\rho=-b_1$, $\ell=u+v\rho/(2m)$,
and $D^2=-m(1-z)/s$.
\[
\begin{array}{c|ccc}
 &\rho&\ell&D\\\hline
1&0&-1/10&5/4\\
2&5/6+\sqrt5/2&-3/40&5/2\\
3&3/2+3\sqrt3/2&-3/56&7/4\\
4&5/3+4\sqrt5/3&-1/20&20/9\\
5&5/6+\sqrt5/3&-2/15&5
\end{array}
\]

Equation~\eqref{map} gives the degree-$m$ endomorphism
$(x,Y)\mapsto(X/\alpha^2,X'Y/\alpha^3)$. The map extends
to the smooth projective curves, fixes infinity and has pullback
$\alpha\eta$. Before rescaling, the differential is unchanged.
Thus this is the normalized quotient by its kernel. The sum of
the abscissas of the nonidentity kernel points is $\rho$, since
opposite points give a double root of $B$ and a point of order
two gives a simple root. V\'elu's formula \cite{velu} writes $X$
as $x$ plus the differences of the translated abscissas and the
kernel abscissas. Translations act trivially on first cohomology,
so $[X\eta]=[(mx-\rho)\eta]$. The pullback of $x\eta$ is therefore
$(-\alpha x-\rho/\alpha)\eta$ in cohomology. It follows that
$\nabla_\theta\eta-\ell\eta$ has eigenvalue $-\alpha$.
The table gives $\ell=-C/(2A)$ in every row. The product rule
now gives the assertion. The mixed vector has the same coordinates
on the conjugate sheets since $A,C$ are rational.
\end{proof}

\section{Regular parameters}\label{regular}
For $a\equiv w\bmod p$ define
\begin{equation}\label{G}
 G_\gamma(x)=(w^p/a)^x T_w f(x)-\gamma(w/a)^x f(x).
\end{equation}
The factors in parentheses are principal units. In this section
$a$ is the Teichm\"uller lift of $w\bmod p$.

\begin{proposition}\label{reg}
Suppose $1-z$ is a unit and take $\gamma=\chi p$.
For $p\ge5$ in Table~\ref{tab}, $p\nmid b$, there exists $Q$ with
\[
 G_\gamma=K_a Q,\qquad Q\in p^3\AAp,\qquad
 Q(x)\equiv Q(0)\pmod{p^4\AAp}.
\]
At $p=3$ in row 2, $G_{-3}=K_aQ$ with $Q\in3\AAp$.
\end{proposition}
\begin{proof}
By the table of squares and $p\nmid s$, the extension generated by
$t,\alpha$ is unramified of degree at most two. In row 2 at $3$ take
the long equation, whose discriminant is a unit. Good reduction
extends the endomorphism over the valuation ring by the N\'eron
mapping property \cite[Proposition~5.7.26 and Theorem~5.7.30]{poonen}.
The special fibre of the conjugate equation is its Frobenius twist.
Crystalline naturality intertwines the conjugate endomorphism
with the original one. Thus in the two eigenbases the first
cohomology map preserves the lines if $(-m/p)=1$ and exchanges
them otherwise. The eigenvalues are considered in characteristic
zero. The middle product is consequently an eigenvector after
closing the parameter, by Lemmas~\ref{comparison} and \ref{mixed}.
Write its eigenvalue as $\gamma_*$, so $\gamma_*^2=p^2$.

We determine its sign by the argument of \cite[(M4)]{periods}.
At the variable $w$ the analytic square root giving $\det F(w)/p^3$
is
\[
 (1-Nw)^{3(p-1)/2}
 \left(\frac{1-Nw^p}{(1-Nw)^p}\right)^{3/2}.
\]
The second factor is the binomial power congruent to one modulo
$p$. The determinant identity and agreement at zero identify this
root by continuation. Thus at $a$ its square is one and its value
is $\delta=((1-z)/p)$. Transport conjugates $F_{\cl}(w)$ to $F(a)$,
since $T_a((w/a)^x f)=(w^p/a)^xT_w f$. The determinant of a
scaled symmetric square of a diagonal or antidiagonal map is,
respectively, the cube or the negative cube of the middle
multiplier, by taking the images of the three basis products.
Consequently
\[
 \delta p^3=\left(\frac{-m}p\right)\gamma_*^3,\qquad
 \gamma_*=\delta\left(\frac{-m}p\right)p=\chi p.
\]
In row 2 at $3$ this gives $-3$. Transport of the eigenrow now
says precisely that $G_\gamma$ has zero remainder at $a$.

For $p\ge5$ all coefficients of $G_\gamma$ in degrees at least three
belong to $p^3\Zp$. Indeed for the first term use
Lemma~\ref{digits} and $v_p([x^j]\kappa^x)\ge j-v_p(j!)$
for $\kappa\in1+p\Zp$. For the second term $\gamma$ contributes
one digit, compensating the affine factor. The remainder fixes
degrees below three and has norm at most one, so the low coefficients
also have order at least three and the quotient belongs to
$p^3\AAp$. At $3$ all positive-degree coefficients have order at
least one and the same argument gives the weaker conclusion.

To obtain the final digit, write $T_wf=\Phi_0 V$. We have
$V(0)=S(p)\in p\Zp$ from \eqref{G} at zero and
$[x^j]V\in p^j\Zp$ by the digit estimates. Thus
$(\Phi_0-1)V\in p^4\AAp$. For $j\ge4$, $j-v_p(j!)\ge4$
at $p\ge5$, and for $j\ge3$ the same bound is at least three.
The two terms of \eqref{G} therefore have degree at most three
modulo $p^4$. If $Q/p^3$ had nonconstant reduction its highest
coefficient would survive three degrees higher after multiplication
by $K_a$, because $1-Na$ is a unit. This proves the proposition.
\end{proof}

\section{The disc above the branch value}\label{branch}
Suppose $p\mid b-N$ in Table~\ref{tab}, so $p\ge5$.
Set $a=1/N$ in \eqref{G}. The polynomial $K_ax^{j-2}$ has
degree $j$ with leading coefficient $-(2j-1)/2$ for $j\ge2$.
In descending division of $x^j$, a path of reductions passes each
degree at most once. Both the quotient and the linear remainder
$\rem_* $ therefore lose at most
\begin{equation}\label{loss}
 L_j=\sum_{i=2}^j v_p(2i-1)=v_p((2j)!)-v_p(j!)
 \le j/(p-1)+\log_p(2j)
\end{equation}
digits, by counting odd multiples of each power of $p$.
We take $L_0=L_1=0$. Thus series with coefficient valuations at
least $j/2-O(1)$ can be divided termwise, producing a restricted
quotient. Both terms of \eqref{G} are in this range.

\begin{lemma}\label{disc}
There is a scalar $\gamma$ in $\sq$ with $\gamma^{12}=p^{12}$
and $\rem_*G_\gamma=0$.
\end{lemma}
\begin{proof}
We adapt \cite[Proposition~8.7]{digit} and
\cite[Lemma~28.2]{periods} to the present signatures, including
the branch prime 5. On the disc $|T|_p<1$ set
$\tau=(1-T)/2$, $z(T)=1-T^2$. Both elliptic equations of
Lemma~\ref{comparison} have good reduction throughout the disc.
The convergent Taylor isomorphism provides horizontal bases on it.
For a horizontal dual section $h$, let
$y=\langle\eta^2,h\rangle$. The equation in the cyclic basis is
\[
 (\theta^3-zH(\theta))y=0,\qquad
 \theta=-\frac{1-T^2}{2T}\frac{d}{dT}.
\]
The solution space from these pairings has dimension three by
cyclicity away from zero. In the equation applied to $T^j$ the
coefficient of $T^{j-4}$ is $-j(j-1)(j-2)/8$, using
$[x^2]H=3/2$. Thus the initial three Taylor coefficients determine
the solution. The equation preserves parity and the reflection of
an analytic solution is a solution in the same three-dimensional
space, by uniqueness of the Taylor recursion. We obtain two even
solutions with independent initial pairs $(y(1),\theta y(1))$ in
the $z$ variable. They converge on $|z-1|_p<1$.

For either even solution write
\[
 \mathcal Y(y,v;G)=\sum_{j\ge0}[x^j]G\,(\theta^jy)(v).
\]
At $v=1$ this evaluates $\rem_*G$ against that initial pair,
since $Q(\theta)z=zQ(\theta+1)$ kills the contribution of $K_aQ$
in the differential equation. For polynomials this is an equality
of finite sums and \eqref{loss} extends it by continuity.
Multiplication of $G$ by $\kappa^x$ with
$|\kappa-1|_p\le p^{-1}$ replaces $v$ by $\kappa v$, by the
exponential Taylor series of $\theta$ as in
\cite[Lemma~8.5]{digit}. Convergence also follows from the
estimate below.

Use the lift $T\mapsto T^p$. Write $w_T=z(T)/N$,
$z'=1-T^{2p}$ and $\kappa=Nw_T^p/z'$. Then
$\kappa\in1+p\Zp[[T]]$ by reduction in characteristic $p$.
Write $\mathcal F(T)$ for geometric Frobenius on the symmetric
square from the lifted fibre. On the outer annulus where
Lemma~\ref{comparison} holds the change of lift gives
\begin{equation}\label{pair}
 \mathcal Y(y,z';\kappa^xT_{w_T}f)
 =c\langle\mathcal F(T)^{-1}f(\nabla_\theta)\eta^2(T),h(T^p)\rangle .
\end{equation}
Indeed take $p^{-\epsilon}<|T|_p<1$ with
$4p\epsilon<1/8$, shrinking $\epsilon$ if needed for the
geometric comparison. Then $|1-Nw_T^p|_p=|T|_p^{2p}$.
The two lifts are $T^\sharp=T^p\kappa_1^{1/2}$ and $T^p$,
where $\kappa_1=(1-Nw_T^p)/T^{2p}$ has
$|\kappa_1-1|_p\le p^{-1+2p\epsilon}<1$. Both therefore
belong to the same good disc. The horizontal dual section
identifies their evaluations by transport. In $z$ the change
is multiplication by $\kappa$, taking $z'$ to $Nw_T^p$,
and for an even solution no choice of square root intervenes.
On the annulus each polynomial remainder pairs against the
solution at $Nw_T^p$ by the differential equation. As $|T|_p<1$,
the division is not asserted to be a contraction here. Rather,
the monomial rows grow at most as $p^{2p\epsilon j}$, by the
denominator bound of Lemma~\ref{comparison} with $|w_T|_p=1$.
The coefficient decay $p^{-j/2}$ permits passage to the sum.

Both sides continue through the punctured open disc. On
$|T|_p\le p^{-\delta}$ use the $z$-disc of radius
$p^{-\min(2p\delta,1/4)}$ about 1. Differentiation with $\theta$
costs at most $p^{1/4}$ there, while the $j$th coefficient on
the left is bounded by $p^{-j/2}$ by Lemma~\ref{digits} and
the principal unit exponential. Thus the left side converges
uniformly. On the right Frobenius is constant in horizontal
bases and multiplication by $T^2$ clears any pole from the
affine differential operator. Analytic continuation proves
\eqref{pair} at $T=t$.

The field $K=\sq(t,\alpha)$ has ramification index and residue
degree at most two since $p$ is odd and it is a compositum of
quadratic extensions. Choose a lift $\sigma$ of residue Frobenius.
It satisfies $\sigma^2=1$, $\sigma(t)=\pm t$. Parallel transport
from $t^p$ to $\sigma(t)$ agrees with crystalline transport:
for $a_0$ in the maximal ideal of the valuation ring of $K$,
\[
 v_p(a_0^j/j!)\ge j/2-(j-1)/(p-1)>0,\qquad j\ge1.
\]
These divided powers converge to zero, agree with the canonical
ones on $p$ and respect reduction modulo $p^r$ since
$v_p((p^r u)^j/j!)\ge r$ for integral $u$, together with the
binomial expansion for divided powers. Hence for $k$ the residue
field and $\mathcal O_K$ the valuation ring, $W_r(k)\to
\mathcal O_K/p^r$ respects the divided powers on the kernels of
reduction to $k$. Apply smooth lift comparison and crystalline
base change \cite[Theorems 7.1, 7.8 and Corollaries 7.4, 7.11]{BO}
as in \cite[\S8.4]{digit}. In degree one the smooth proper
elliptic model has free de Rham cohomology commuting with base
change, so passage to the limit and inversion of $p$ identify
the two cohomologies. In the integral coordinate $T$ the
crystalline identification of the two lifts uses the covariant
derivatives multiplied by $(\sigma(t)-t^p)^j/j!$. The displayed
estimate makes that sum converge, and evaluation against a
horizontal dual section identifies it with Taylor transport.
The endomorphism extends by good reduction even at the primes
dividing its degree. The extension and its conjugate intertwine
by naturality under relative Frobenius, hence
the mixed product is carried to the mixed product. The vector
$f(\nabla_\theta)\eta^2$ has the same rational coordinates on
both sheets. By evenness of $y$, \eqref{pair} at $t$ gives
\[
 \mathcal Y(y,1;(w^p/a)^xT_w f)
 =\gamma\mathcal Y(y,1;(w/a)^xf)
\]
for the multiplier $\gamma$ of the scaled inverse on that vector.
The two independent initial pairs imply $\rem_*G_\gamma=0$.

The constant remainder of $(w/a)^x f$ is $C\bmod p$. Its terms
in degree $j\ge2$ have valuation at least $j-1-v_p((j-1)!)$
before division, strictly greater than $L_j$. For $2\le j\le8$
count the odd multiples of $p=5,7,11,13$ directly, with no
loss for larger primes. For $j\ge9$ use \eqref{loss} and
$v_p((j-1)!)\le(j-1)/4$. Since $p\nmid C$ at each listed branch,
this component gives $\gamma\in\sq$. On first cohomology two
geometric steps have determinant $p^2$. The composite preserves
the unordered eigenline pair, so on the middle product the
multiplier is $\pm p^2$. The two scaled inverse steps have
multiplier $\gamma^2=c^2/(\pm p^2)$, as $\gamma$ is rational.
Lemma~\ref{comparison} gives the asserted twelfth power.
\end{proof}

\begin{lemma}\label{cert}
At every listed branch $\gamma=\chi p$ and
$G_{\chi p}=K_aQ$ with $Q\in p^3\AAp$ and
$Q(x)\equiv Q(0)\bmod p^4\AAp$.
\end{lemma}
\begin{proof}
We give a bounded rational calculation determining the sign and
the last digit. Every coefficient of degree $j$ of $G_{\chi p}$
has valuation at least $j/2$, by Lemma~\ref{digits} and the
exponential bound, using the extra $p$ on the affine term.
For $j\ge29$,
\[
 \lceil j/2\rceil-L_j\ge j/4-\log_5(2j)>4 .
\]
The right side is increasing there. Reduction modulo the monic
polynomial $\prod_{i=0}^{28}(x-i)$ has integral coefficients
on every monomial. Since $L_j$ is nondecreasing, both the omitted
monomials and their reductions contribute zero modulo $p^4$ to
the division. This proves the sufficiency of interpolation without
any factorial loss.

For reproducibility start with the following 29 rational values:
\[
 y_j=\frac{\sum_{i=0}^{p-1} w^{pj+i} f(pj+i)g_d(pj+i)}
                 {a^j g_d(j)}
       -\chi p(w/a)^jf(j),\qquad 0\le j\le28.
\]
Let $P=\sum_{k=0}^{28}(\Delta^ky_0/k!)\prod_{i<k,\ i\ge0}(x-i)$
with forward difference $\Delta$. Starting at $j=28$ and ending
at $j=2$, record $q_{j-2}=-2[x^j]P/(2j-1)$ and replace
$P$ by $P-q_{j-2}K_ax^{j-2}$. The resulting bounds are
\[
 \min_{i=0,1} v_p([x^i]P)\ge4,\qquad
 \min_{i>0}v_p(q_i)\ge4,\qquad v_p(q_0)\ge3 .
\]
The rowwise outputs below give $-q_0/p^3$ reduced modulo $p$.
All operations above are in $\mathbb Q$ and specify the
calculation for every entry.
\[
 \begin{array}{c|rrrrr}
 \text{row}&1&2&3&4&5\\
 p&5&5&7&5&5\\
 \chi&-1&1&1&-1&-1\\
 -q_0/p^3\bmod p&0&3&4&4&1
 \end{array}
\]
Subtract the two remainder equations for $\chi p$ and $\gamma$.
By the unit component in Lemma~\ref{disc} we get
$\gamma\equiv\chi p\bmod p^4$. The reduction map is injective
on twelfth roots of unity at these primes, since $p\nmid12$.
Thus $\gamma=\chi p$ and the quotient bounds hold for the exact
series as claimed.
\end{proof}

\section{From the quotient to every endpoint}\label{endpoint}
Take $a$ from the applicable regular or branch case. Evaluating
\eqref{G} at $x=j$, multiplying by $g_d(j)a^j$ and summing for
$0\le j<n$ counts each summand at length $pn$ exactly once.
On the right the terms are
\[
 j^3g_d(j)a^jQ(j)-(j+1)^3g_d(j+1)a^{j+1}Q(j+1).
\]
Hence for all $n\ge1$,
\[
 S(pn)-\gamma S(n)=-n^3g_d(n)a^nQ(n).
\]
For $p\ge5$ we get $R(n)=-(a/w)^nQ(n)/p^3$ with
$a/w\equiv1\bmod p$. Proposition~\ref{reg} and Lemma~\ref{cert}
prove Theorem~\ref{A}. The computation also proves the following
general principle. For any unit regular parameter $w$ in either
signature at $p\ge5$, an integral affine weight with closed
eigenvalue $\gamma\in p\Zp$ has this same constant residue
property with $\gamma$ replacing $\chi p$. Indeed after
identification of the eigenvalue the remainder argument and
telescoping use only the digit bounds and that eigenrow.

\section{Exact denominators}\label{den}
Fix a row from 1 to 4. For odd $p$ write
$c(n)=v_p(B_n)$ and $d_p(n)=c(n)+v_p(n)+v_p(2n+1)$.
The method of \cite[\S28.7]{periods} can be applied to the present
factorial ratios because of their particular carry functions.
Legendre's formula says that at each $q=p^a$, $a\ge1$, there
is one contribution to $d_p(n)$ precisely when $n\bmod q$
is zero or at least $(q-1)/2$. At $t=k\bmod q$ the contribution
to $v_p(g_d(k))$ is
\[
 \lfloor2t/q\rfloor+\lfloor3t/q\rfloor\quad(d=3),\qquad
 \lfloor4t/q\rfloor\quad(d=4).
\]
Both functions are nondecreasing and at least one when
$t\ge(q-1)/2$. Thus $v_p(g_d(k))\ge c(k)+v_p(2k+1)$.

\subsection{An odd prime away from the base}
Assume $p\nmid b$. By strong induction we prove
$v_p(S(n))\ge d_p(n)$. At $n=1$ only $p=3$ could matter,
and then the eligible row is 2 with $C=3$.
Whenever $1\le M<n$, the induction hypothesis and
Theorem~\ref{A} give
\[
 v_p(S(pM))\ge 1+v_p(M)+c(M).
\]
Indeed $\gamma S(M)$ has this bound and the endpoint factor has
even the lower bound $1+3v_p(M)+v_p(g_d(M))$.
This suffices for $n=pM$. If $n=pM+r$, $0<r<p$, put
$h=(p-1)/2$. For $r<h$ the digit test gives $d_p(n)=c(M)$.
Every term from $pM$ to $pM+r-1$ has factorial valuation at
least $v_p(g_d(M))$ by monotonicity at every higher power.
This includes $M=0$, taking $S(0)=0$. For $r\ge h$ we have
\[
 d_p(n)=1+c(M)+v_p(2M+1)
       =1+c(M+1)+v_p(M+1)
\]
by the threshold test and $B_{M+1}/B_M=2(2M+1)/(M+1)$.
Apply the endpoint bound with $M+1<n$ and subtract the tail
with indices from $pM+r$ to $pM+p-1$. Each term has one
digit at $p$ and at least $v_p(g_d(M))$ further digits.
This proves the claim.

\subsection{The prime two}
Write $j=n-1-k$ and let $s_2$ denote binary digit sum. The
denominator has valuation
\[
 v_2(\lambda)+1+s_2(n-1)\le v_2(\lambda)+1+s_2(k)+j
\]
by the carry formula. Meanwhile $v_2(g_4(k))=3s_2(k)$ and
$v_2(g_3(k))=4s_2(k)-s_2(3k)\ge2s_2(k)$. Since $v_2(b)\ge6$
and $k+j\ge1$, the numerator bound is sufficient term by term.

\subsection{Three dividing the base}
Here $v_3(b)\ge1$. For $j\ge1$, whenever $q=3^a\ge6j+9$
contributes to $d_3(n)$, the residue of $k$ is at least
$(q-3)/2-j\ge q/3$. This supplies one factorial digit.
For $j\ge2$, $3^{j+1}\ge6j+9$ by induction, so $b^j$ covers
all smaller powers. For $j=1$, apart from $3$ only $9$ can
be missed. A deficit there requires $n\equiv4\bmod9$, whence
$k\equiv2\bmod3$ and already the first factorial digit contributes
at least two. Thus every earlier term has the required valuation.

For $j=0$, all powers $q\ge9$ are covered. Only $q=3$ at
$n\equiv1\bmod3$ can cause a deficit. In row 3 the weight
$28k+3$ covers it. In rows 1 and 4 the weight is then a unit.
Let $e=v_3(2n+1)>0$. If $2n+1=3^e$, the first $e$ ternary
digits of $n$ are one and all higher digits are zero. At $n-1$
the first power contributes zero and the next $e-1$ powers
contribute one each, since the residue is $(q-3)/2$.
No higher power contributes. The last term has valuation
$e-1=d_3(n)-1$, so earlier terms cannot cancel it.

Otherwise let $h\ge e$ be the first higher position with a nonzero
ternary digit $a$, numbering from zero. At $q=3^{h+1}$ the
residue of $n$ is $aq/3+(3^e-1)/2$. For $a=2$ the factorial
at $n-1$ contributes at least two digits. For $a=1$ maximality
of $e$ implies $h>e$, so this power does not contribute to the
denominator and contributes at least once to the factorial.
In both cases we recover the missing digit.

\subsection{Positivity and the fourth sequence}
In rows 2 and 3 the magnitudes in the alternating sum $S(n)$
decrease strictly. The first ratios are $24\cdot23/(3\cdot1024)$
and $24\cdot31/(3\cdot12288)$. Subsequent ratios are bounded by
$2\cdot256/|b|<1$ by the factorial recurrence. Thus $S(n)>0$,
which gives the sign of $D_n$ and finishes Theorem~\ref{B}.
For example $D_2=-21,-301$ in these two rows, whereas
$D_4=5375431204/3$ in row 4.

For completeness the fourth sequence of Sun 25 uses $b=-2^{15}$,
$f(k)=154k+15$, $g(k)=\binom{6k}{3k}(3k)!/k!^3$ and
$\lambda=10$ in the same definition. This is exactly $T_n$
of \cite[Theorem~28.6, Proposition~28.14]{periods}. The latter
gives positive $(-1)^{n-1}T_n$ for every $n>1$ and reduced
denominator five precisely when $2n+1$ is a power of five,
one otherwise. This clause is prior work.

\section{The prime fourth digit at base \texorpdfstring{$-27$}{-27}}\label{prime}
Here we work entirely in row 5 and use local letters for the
polynomial calculation. Write $\eta=(p/3)$, $m=\lfloor p/3\rfloor$,
$H_n^{(s)}=\sum_{j=1}^n j^{-s}$, $H_n=H_n^{(1)}$ and $L=H_m^{(2)}$.
The argument in this section is independent of the transfer theorem.

\begin{proposition}[Prime evaluation]\label{primevalue}
For every prime $p>3$,
\[
 S(p)\equiv 4\eta p+\frac83\eta p^3 L
 \equiv 4\eta p+\frac43p^3 \mathcal B_{p-2}(1/3)\pmod{p^4}.
\]
\end{proposition}
We prove the proposition after a polynomial summation lemma.
The two exceptional residues contribute already modulo $p^2$.
Their next two digits and those of the ordinary residues will
determine the correction term.

\subsection{A polynomial difference}\label{wzpair}

Use $(u)_k=\prod_{j=0}^{k-1}(u+j)$, with the empty product one.
Set $f(t,k)=15k+4+18t(3k+t+1)/(3k+1)$ and define
\[
\begin{aligned}
D_k(t)&=\frac{(-27)^{-k}(2k)!\,3^{6k}}{(3k)!\,k!^3}
  \big((t+1/3)_k(t+2/3)_k\big)^2,\\
F(t,k)&=D_k(t)\frac{(15k+4)(3k+1)+18t(3k+t+1)}{3k+1},\\
G(t,k)&=-81D_k(t)\frac{k^3(3k-1)(2t+k+1)}{(3t+1)^2(3t+2)^2}.
\end{aligned}
\]
Set $G(t,0)=0$ and cancel common factors before evaluation for $k>0$. The dual pair of \cite[(52)--(54)]{hp}, after the index is extended to a variable, gives
\[
F(t+1,k)-F(t,k)=G(t,k+1)-G(t,k).
\]
This is a polynomial identity. Here is an algebraic verification. With $g(t,k)=G(t,k)/D_k(t)$, the two needed ratios are
\[
 R_t=\left(\frac{(3t+3k+1)(3t+3k+2)}{(3t+1)(3t+2)}\right)^2,
\quad R_k=-\frac{2(2k+1)(3t+3k+1)^2(3t+3k+2)^2}{9(3k+2)(3k+1)(k+1)^3}.
\]
They correspond to shifting $t$ and $k$ by one respectively. They follow by cancelling the rising factorials. Substitution gives
$R_tf(t+1,k)-R_kg(t,k+1)=f(t,k)-g(t,k)$
after multiplication by $(3k+1)(3t+1)^2(3t+2)^2$. To check the expansion, put $T=(3t+1)(3t+2)$ and $A=(3t+3k+1)(3t+3k+2)$. The equality is precisely
\[
\begin{aligned}
 A^2\{(3k+1) f(t+1,k)-18(2k+1)(2t+k+2)\}\\
 =T^2(3k+1) f(t,k)+81k^3(3k-1)(3k+1)(2t+k+1).
\end{aligned}
\]
Both sides are polynomials, so substitution at a zero of a cancelled denominator is legitimate. For $W(t)=\sum_{k=0}^{p-1} F(t,k)$ we have
\[
W(0)=S(p),\qquad W(-1/3)=W(-2/3)=0,\qquad W(t+1)-W(t)=G(t,p).
\]
For $k>0$ the two zeros come from the products and for $k=0$ from $4+18t(t+1)$. More explicitly
\begin{equation}
\begin{aligned}
G(t,p)&=C_p(2t+p+1)\prod_{j=1}^{p-1}\big((t+j+1/3)(t+j+2/3)\big)^2,\\
C_p&=3p^3(3p-1)3^{3p-1}\frac{(2p)!}{(3p)!\,p!^3}.
\end{aligned} \label{product}
\end{equation}
Hence $G(-1-p-t,p)=-G(t,p)$. In the rest of the proof assume $p\ge7$. At 5 the five summands in $S(5)$ reduce to $4,61,465,450,125$ modulo 625, with sum $480$ as required.

\subsection{Two product estimates}\label{est}

Write $d=(1-\eta)/2$, $e=1+d$, so $p=3m+e$. Set $j_0=(p-\eta)/3=m+d$ and $\delta=\eta/3$. We will need
\begin{equation}
C_p(p-1)!^4=\frac{9(3p-1)}p\,3^{3p-3}(1+O(p^3)), \label{estimate}
\end{equation}
\begin{equation}
3^{3p-3}\prod_{i=1}^m(1-p/i)^{-2}\equiv1+\frac{p^2}3L\pmod{p^3}. \label{estimate-two}
\end{equation}
To see \eqref{estimate}, remove $3p$ from $(3p)!/(2p)!$ and use $\prod_{j=1}^{p-1}(1+2p/j)\equiv1\bmod p^3$. This follows from $H_{p-1}^{(2)}\equiv0\bmod p$ by the power sum and $H_{p-1}\equiv0\bmod p^2$ by pairing.

For \eqref{estimate-two}, put $v_i=\lfloor3i/p\rfloor$. The nonzero residues of $3i$ in least positive form give $\prod_{i=1}^{p-1}(1-pv_i/(3i))=3^{1-p}$. Taking the truncated logarithm through degree two yields
\[
\log(3^{3p-3})\equiv p\sum_{i=1}^{p-1}\frac{v_i}{i}
+\frac{p^2}6\sum_{i=1}^{p-1}\frac{v_i^2}{i^2}\pmod{p^3}.
\]
The sums on the right are $2H_{p-1}-H_m-H_{p-1-m}\equiv-2H_m-pL\bmod p^2$ and $4H_{p-1}^{(2)}-L-3H_{p-1-m}^{(2)}\equiv2L\bmod p$. Adding $-2\sum_{i=1}^m\log(1-p/i)$ gives $p^2L/3$, proving \eqref{estimate-two}.

\subsection{The lower residues}\label{low}

Take an indeterminate $z$, and let $x=z+1$, $A=x-2/3$, $B=x-1/3$. Congruences in $z$ are coefficientwise. For $0\le i<m$ the two products indexed by $j$ in \eqref{product}, at $t=i+pz$, each contain exactly one factor divisible by $p$. Those factors are $pA,pB$ in some order. Indeed the integers $3(i+j)+1$
and $3(i+j)+2$ encounter $p,2p$ once in the two ranges,
with neither $0$ nor $3p$ present. Modulo $p$, the remaining products are $-1/(i+1/3)$ and $-1/(i+2/3)$ by Wilson's theorem. Thus
\[
G(i+pz,p)\equiv-9p^3 A^2B^2
 \frac{2i+1}{(i+1/3)^2(i+2/3)^2}\pmod{p^4}.
\]
The rational factor equals $3((i+1/3)^{-2}-(i+2/3)^{-2})$. The negatives of $1/3,2/3$ have representatives $m,p-1-m$ in the order indicated if $\eta=1$ and in reverse order otherwise. Consequently the sum of the rational factors is
\[
3\eta\left(L-H_{p-1-m}^{(2)}+H_{p-1-2m}^{(2)}\right)
\equiv3\eta(3L+9d)\pmod p.
\]
Here $p-1-2m=m+d$ and $H_{m+d}^{(2)}\equiv L+9d$. We obtain
\begin{equation}
\sum_{i=0}^{m-1}G(i+pz,p)\equiv-27\eta p^3 A^2 B^2(3L+9d)\pmod{p^4}. \label{ordinary}
\end{equation}

\subsection{The exceptional residue}\label{edge}

At $t=m+pz$, the two products in \eqref{product} before squaring are
\[
\prod_{j=1}^{p-1}(j+pA),\qquad
\prod_{j=1}^{p-1}(j+\delta+pA).
\]
The first equals $(p-1)!(1+O(p^3))$. Insert $j=0$ in the second, isolate $j=j_0$ with $j_0+\delta+pA=pB$, and use $j+\delta+pA=j-j_0+pB$. The second product is
\[
\frac{pB(-1)^{j_0}j_0!(p-1-j_0)!}{\delta+pA}
\left(1+p^2B H_{j_0}^{(2)}+O(p^3)\right).
\]
In fact the sum of the reciprocals of the nonzero differences $j-j_0$ is $H_{p-1-j_0}-H_{j_0}\equiv pH_{j_0}^{(2)}\bmod p^2$, while the sum of the inverse squares vanishes modulo $p$. The factorial product with its sign is $(p-1)!\prod_{i=1}^{j_0}(1-p/i)^{-1}$.

Only relative precision $p^3$ is needed after the leading $p$. The extra factor from extending \eqref{estimate-two} to $j_0=m+d$ is $1+d(6p+21p^2)$ modulo $p^3$. Also $2t+p+1=\delta+p(2A+1)$ and
\[
\frac{\delta+p(2A+1)}{(\delta+pA)^2}
\equiv\delta^{-1}\left(1+\frac p\delta-\frac{p^2}{\delta^2}(A^2+2A)\right)\pmod{p^3}.
\]
Combining these formulas with \eqref{estimate} and \eqref{estimate-two} yields
\begin{equation}
G(m+pz,p)\equiv-27\eta p B^2\left[1+p^2
\left((2x-1/3)L-9(x+1/3)^2+d(18x-3)\right)\right]\pmod{p^4}. \label{edge-formula}
\end{equation}
For example the linear terms in the normalized product cancel since $-3+3\eta+6d=0$. All inverses in this step have unit constant terms and the expansions truncate modulo the indicated power.

\subsection{Summing a complete cycle}\label{cycle}

Let $\Phi(x)$ denote the sum of \eqref{ordinary} and \eqref{edge-formula}, with $z=x-1$. In the middle range $m<i<p-1-m$ the two extracted factors are $p(x-1/3)$ and $p(x+1/3)$. Their squared product is even in $x$. The remaining factor modulo $p$ is proportional to $(2i+1)/((i+1/3)(i+2/3))^2$, which changes sign under $i\mapsto p-1-i$. The middle range therefore contributes zero modulo $p^4$. Adding the other exceptional index to the upper range gives
$-\Phi(-x)$ by \eqref{product}, since
$-1-p-(i+pz)=p-1-i+p(-z-2)$. Now
\[
\begin{aligned}
2x-1/3+3A^2&=3x^2-2x+1,\\
18x-3+9A^2&=9(x+1/3)^2.
\end{aligned}
\]
Thus the part of the cubic correction independent of $L$ is even after multiplication by $B^2$. Taking the odd part gives
\begin{equation}
W(p(z+1))-W(pz)
\equiv\eta\left(36p x+p^3 L(216x^3+48x)\right)\pmod{p^4}. \label{cycle-formula}
\end{equation}

\subsection{Summation at a fractional endpoint}\label{cont}
\begin{lemma}[Polynomial continuation]\label{polycont}
For $p\ge7$ prime and an indeterminate $u$, let $J=u(u+1)/2$.
Coefficientwise in $\Zp[u]$ one has
\[
 W(pu)-W(0)\equiv\eta\{36p J+p^3L(216J^2+48J)\}\pmod{p^4}.
\]
\end{lemma}
\begin{proof}
One must justify summing \eqref{cycle-formula} at a nonintegral upper limit. Let $E(z)$ be the polynomial difference between its two sides, using the exact left side. The coefficient of $z^r$ in $E$ has valuation at least $\max(4,r-1)$ by the coefficientwise congruence, \eqref{product}, and $v_p(C_p)=-1$. The polynomial sum $\sum_{z=0}^{u-1}z^r$ has coefficients of valuation at least $-\lfloor\log_p(r+1)\rfloor$. Indeed expand $z^r$ in falling factorials with integer coefficients and sum each such factorial of degree $j$ by dividing the falling factorial of degree $j+1$ in $u$ by $j+1$. For $p\ge7$ the combined bound is at least four for every $r$. Hence summing \eqref{cycle-formula} for integral $u$ gives a polynomial identity with error in $p^4\Zp[u]$. The sums of $x$ and $x^3$ for $x=1,\ldots,u$ are $J$ and $J^2$ respectively, as follows by taking consecutive differences. This proves the lemma.
\end{proof}
\subsection{The prime sum}\label{finish}
\begin{proof}[Proof of Proposition~\ref{primevalue}]
For $p\ge7$ set $u=-1/3$ in Lemma~\ref{polycont}.

At that value $W(pu)=W(m+pu)=W(-e/3)=0$. The equality between the first two values is exact because each summand $G(i+pu,p)$ in \eqref{ordinary} has the factor $A^2=0$. Finally $\sum_{x=1}^u x=u(u+1)/2=-1/9$ and $\sum_{x=1}^u x^3=1/81$ at $u=-1/3$. Therefore
\[
-S(p)\equiv\eta\left(-4p+p^3L(216/81-48/9)\right)\pmod{p^4}.
\]
This gives the first congruence of Proposition~\ref{primevalue}. At 5 the direct residues in Subsection~\ref{wzpair} give the same conclusion. Finally $L\equiv\sum_{j=1}^m j^{p-3}\equiv -\mathcal B_{p-2}(m+1)/2\bmod p$ by the Bernoulli difference identity. Indeed the generating function gives $\mathcal B_n(X+1)-\mathcal B_n(X)=nX^{n-1}$ and $\mathcal B_n(1-X)=(-1)^n \mathcal B_n(X)$, so $\mathcal B_{p-2}(1)=0$. The coefficients through degree $p-2$ are integral at $p$ by inversion of $(\exp(t)-1)/t$ through that degree. Now $m+1$ reduces to $2/3$ for $\eta=1$ and $1/3$ otherwise. Reflection gives $\mathcal B_{p-2}(1/3)\equiv2\eta L\bmod p$, completing Proposition~\ref{primevalue}.
\end{proof}

\section{Fourth digits at arbitrary lengths}\label{applications}
\begin{proof}[Proof of Corollary~\ref{C}]
At $b=-1024$ the congruence of Mao and Wen
\cite[Theorem~1.2]{mao} reads
$S(p)-3\chi p\equiv3p^3E_{p-3}\bmod p^4$. Since $g_4(1)=24$,
Theorem~\ref{A} gives $R(n)/b\equiv E_{p-3}/8$, Sun's (2.25).
At $b=-27$ we have $S(1)=4$, $g_3(1)=12$ and
$\chi=(p/3)$ by reciprocity. Theorem~\ref{A} and
Proposition~\ref{primevalue} give
\[
 R(n)\equiv R(1)=\frac{-27}{12}\frac{S(p)-4\chi p}{p^3}
 \equiv\frac{-27}{12}\frac43\mathcal B_{p-2}(1/3)
 =-3\mathcal B_{p-2}(1/3)\pmod p .
\]
This includes the branch prime $5$ and all $p\mid n g_3(n)$.
\end{proof}

The unweighted assertion of Sun 27(i) is distinct. For $p>3$,
$p\ne5,13$, reduce the first component of
\cite[Theorem~14.4]{periods} modulo $p^2$ at $108/b=-4$.
It yields $4x^2-2p$ for $p=x^2+15y^2$, and
$2p-12y^2=20x^2-2p$ for $p=5x^2+3y^2$, with zero when
$(-15/p)=-1$. At 13 the individual terms modulo 169 are
\[
 1,\quad 131,\quad 7,\quad 148,\quad 116,\quad 130,\quad 143,\quad 0,\quad 0,\quad 0,\quad 0,\quad 0,\quad 0
\]
and sum to zero modulo 169. There is no displayed branch at 5.

\section{The fourth digit from two companion periods}\label{companions24}
We compute a linear coefficient at the cubic parameter of row 1 by cancelling three differential
errors. This step uses the level-three quotient estimates and the two
affine evaluations of Pineda Montoya and Men{\dj}u{\v s}i{\'c}
\cite[Theorems~15.13 and~17.1, \S\S17.2--17.3]{periods}.
Write $\theta_y=y\,d/dy$, $\eta=(p/3)$ and
\[
 A_p=S(p)=\sum_{k=0}^{p-1}(5k+1)g_3(k)(-192)^{-k}.
\]
In this section $A$ denotes the modular period below, independently of the coefficient in Table~\ref{tab}.

\begin{proposition}\label{prime24}
For every prime $p\ge5$,
\[
 A_p\equiv \eta p+\frac5{18}p^3\BB_{p-2}(1/3)\pmod {p^4}.
\]

\end{proposition}
\begin{proof}
For $5\le p\le47$ the least residues of $A_p$ modulo
$p^4$ and $B=\BB_{p-2}(1/3)$ modulo $p$ follow by the defining
sum and $B\equiv 2\eta\sum_{j=1}^{\lfloor p/3\rfloor}j^{-2}$ as proved at the end of Section~\ref{prime}.
\[
\begin{array}{c|rrrrrrr}
p&5&7&11&13&17&19&23\\ \hline
A_p&620&1379&7975&15392&29461&75468&121647\\
B&3&6&4&7&8&13&13
\end{array}
\]
\[
\begin{array}{c|rrrrrr}
p&29&31&37&41&43&47\\ \hline
A_p&634085&178777&607873&2274352&1272155&4152873\\
B&24&3&21&4&6&3
\end{array}
\]
Henceforth $p>47$. Use the parameter
$t=27h_3/(1+27h_3)$, where
$h_3=q\prod_{n\ge1}((1-q^{3n})/(1-q^n))^{12}$.
Put $f=t(1-t)$, $z=4f$, $c=1-2t$ and $\partial=q\,d/dq$. Let
\[
 a_j=\binom{2j}j^2\binom{3j}j\,108^{-j},\qquad
 A=\sum_{j\ge0}a_jz^j,\qquad P=\sum_{j=0}^{p-1}a_jz^j.
\]
Use the canonical quotient $\phi$ given at the cusp by $q\mapsto q^p$.
In the generic localization of the $t$-line we have
\[
 \partial t=fA,\qquad \partial=cA\theta_z,\qquad
 Q=A/A^\phi\equiv P\pmod{p^3}
\]
by \cite[(N6.2) and the proof of Theorem~15.9]{periods}. For the precision $p^3$ in the quotient, apply Beukers \cite[Corollary~6.2 and \S9.3]{Be24} in the parameter $z/108=h_3/(1+27h_3)^2$. All quotient computations
precede local Laurent expansion at the centre.
Set $Z=(P-Q)/p^3$. For the operator
\[
 \mathcal L=\theta_z^3-z(\theta_z+1/2)(\theta_z+1/3)(\theta_z+2/3)
\]
we have $\partial^3(Y/A)=cA^2\mathcal L Y$.
Indeed the leading coefficients agree by $c^2=1-z$. The solutions on
both sides are spanned by $A,A\log q,A(\log q)^2$ by the symmetric
square equation. Explicitly, $A={}_2F_1(1/3,2/3;1;t)^2$ by Clausen's
identity and the quadratic transformation. The Wronskian of the Gauss
equation is proportional to $1/f$, so $\partial t=fA$ gives $\log q$
as the ratio of two solutions up to an affine change.
The recurrence gives $\mathcal L P=-p^3a_pz^p$, with $a_p\equiv1/9\bmod p$
by Lucas' theorem. Also $\partial^3(1/A)=zG$ for $G=-cA^2/9$.
Since $Q/A=1/A^\phi$ and $\partial\phi=p\phi\partial$, it follows that
\begin{equation}\label{newerr24}
 \partial^3(Z/A)\equiv z^p(G-G^\phi)\pmod p.
\end{equation}

For $\sigma=+1,-1$ respectively put
\[
 (X_+,D_+)=(t/(t-1),1-t),\qquad (X_-,D_-)=((t-1)/t,t).
\]
Let $V_\sigma=D_\sigma A$ and $P_\sigma=\sum_{j=0}^{p-1}v_jX_\sigma^j$,
where $v_{-1}=0$, $v_0=1$ and
\[
 (j+1)^3v_{j+1}=(2j+1)(j^2+j+5/9)v_j-j^3v_{j-1}\quad (j\ge0).
\]
These are the level-three companion truncations of
\cite[\S17.2]{periods}, with $\partial=\sigma A\theta_{X_\sigma}$. Set
$Q_\sigma=V_\sigma/V_\sigma^\phi$,
$Z_\sigma=(P_\sigma-Q_\sigma)/p^3$ and
$G_\sigma=-A^2(1-4D_\sigma/9)$. By \cite[(17.3)]{periods},
$Z_\sigma$ is integral at the generic point and
\[
 \partial^3(Z_\sigma/V_\sigma)
 \equiv \sigma X_\sigma^p(G_\sigma-G_\sigma^\phi)\pmod p.
\]
The key identity is $G=(G_--G_+)/4$. Thus in characteristic $p$ the
third derivative of
\[
 Z/A+\frac{z^p}{4}\sum_{\sigma=\pm1}X_\sigma^{-p}Z_\sigma/V_\sigma
\]
vanishes. Its Laurent expansion at the cusp has only powers of $q^p$.
Multiplying by $A^\phi$ preserves this property and yields a rational
function of $t$ over $\Fp$. Indeed the canonical root $t^\phi$ is
rational at each finite precision in the generic localization by
successive lifting of the simple generic root, and $Q=pf(t^\phi)/(f(t)\,dt^\phi/dt)$ is recovered
from $\partial t=fA$ by differentiating $t^\phi$ before reduction
as in \cite[(N6.4), \S17.3]{periods}. Since $\partial t\ne0$ modulo $p$,
the rational function has zero $t$-derivative. Hence
\begin{equation}\label{comb24}
 \overline Z+\frac{z^p}{4}
 \sum_{\sigma=\pm1}X_\sigma^{-p}\frac{\overline Z_\sigma}{D_\sigma}
 =\overline Q\,W(t^p),\qquad W\in\Fp(t),
\end{equation}
where bars denote reduction modulo $p$.

We extract the linear coefficient at $t_0=-1/8$. Use the coordinate
$u$ of \cite[proof of Theorem~15.13, rows 24 and 25]{periods},
\[
 j_3(t)=\frac{27(1+8t)^3}{t(1-t)^3},\qquad
 u^3=\frac{j_3(t)}{[(t-t_0)^3]j_3(t)},\quad
 u'(t_0)=1,\quad u''(t_0)=64/9 .
\]
Here $[(t-t_0)^3]$ denotes coefficient extraction. Put $J=f\,du/dt$,
$C=1/J$, $C_\sigma=D_\sigma/J$, $U=u^\phi$ and
$E_*=p/(dU/du)$. The mirror equation gives exactly
\[
 Q/C=E_*/C(U),\qquad Q_\sigma/C_\sigma=E_*/C_\sigma(U).
\]
For clarity we recall the local estimates of \cite[\S17.3, proof of
(17.5)]{periods} and their application to $C$. We have $U\equiv u^p\bmod p$
and $U(\zeta u)=\zeta^p U(u)$ for a primitive cube root $\zeta$.
At an ordinary centre ($\eta=1$), $U(0)=0$ and $E_*$ is a regular unit.
At a supersingular centre ($\eta=-1$), $E_*$ has order two modulo $p$,
is regular modulo $p^3$ and has pole order at most four modulo $p^4$.
The pole order of $U$ is at most three modulo $p^4$, hence at most one
by symmetry. In particular $Q,Q_\sigma$ have pole order at most four
modulo $p^4$ since $U-u^p$ is divisible by $p$.
For $F=C,C_+,C_-$ this gives
\begin{equation}\label{exp24}
 [u]\big(E_*/F(U)\big)\equiv\eta p(1/F)'(0)\pmod{p^4},
\end{equation}
with the derivative taken in $u$. Indeed $[u]E_*=0$ by symmetry.
In the ordinary case the linear coefficient of $E_*U$ equals $p$
by $E_*\,dU/du=p$. In the supersingular case only the simple pole
of $U$ paired with $[u^2]E_*$ contributes to $[u](E_*U)$, giving
$-p$ by the same derivative identity. Negative powers in $E_*$
are divisible by $p^3$ and the positive coefficients of $U$ through
degree five are divisible by $p$. Powers $U^2,U^3$ give zero by
symmetry in this case. For higher powers at least one factor may be
taken to be $u^p$ in every surviving term, so the linear coefficient
vanishes. This proves \eqref{exp24}.

The left side of \eqref{comb24} has pole order at most four.
Since $\overline Q$ has order zero or two, a pole of $W(t^p)$ would
give a pole of order at least $p-2$. Thus $W(t^p)$ is regular here.
After division by $C$ the right side has zero linear coefficient
by symmetry of $E_*$ and $U\equiv u^p\bmod p$. The $p$th-power
factors on the left can be replaced by their constants for this
coefficient because the pole orders are less than $p-1$. Hence
\[
 [u](\overline Z/C)+\frac{z_0}4\sum_{\sigma=\pm1}
 X_\sigma(t_0)^{-1}[u](\overline Z_\sigma/C_\sigma)=0,
 \qquad z_0=-9/16.
\]
At the centre $c_0=5/4$, $C\theta_z u=1/c_0$,
$C_\sigma\theta_{X_\sigma}u=\sigma D_\sigma$ and
\[
 -\theta_z\log C=1/5,\quad
 -\theta_{X_+}\log C_+=1/8,\quad
 -\theta_{X_-}\log C_-=7/8.
\]
These follow by substituting $u''(t_0)=64/9$. Write
\[
 R_+=((8\theta_{X_+}+1)P_+)(1/9)-\eta p,\qquad
 R_-=((8\theta_{X_-}+7)P_-)(9)-7\eta p .
\]
Using \eqref{exp24} and $(D_+X_+,D_-X_-)(t_0)=(1/8,-9/8)$,
the coefficient identity becomes
\[
 \frac{A_p-\eta p}{4p^3}-\frac9{64p^3}(R_++R_-/9)\equiv0\pmod p .
\]
In the notation of \cite[\S15.4]{periods}, $v_j=V_j^{(3)}/27^j$, so $X_+=1/9$ and $X_-=9$ give bases $243$ and $3$, respectively. By \cite[Theorem~17.1, rows 25 and 24]{periods},
$R_+\equiv-22p^3U_{p-3}/3$ and $R_-\equiv278p^3U_{p-3}/3$
modulo $p^4$. Here $\sum U_n x^n/n!=1/(2\cosh x-1)$.
Consequently $A_p-\eta p\equiv5p^3U_{p-3}/3\bmod p^4$.

Finally let $E_n(x)$ be the Euler polynomials with generating function
$2e^{xy}/(e^y+1)$. Averaging at $x=1/3,2/3$ gives
$E_n(1/3)=3^{-n}U_n$ for even $n$. The generating functions also give
\[
 E_n(x)=\frac{2}{n+1}
 \big(\BB_{n+1}(x)-2^{n+1}\BB_{n+1}(x/2)\big).
\]
For $m=p-2$, duplication and reflection give
$\BB_m(1/6)=(2^{1-m}+1)\BB_m(1/3)\equiv5\BB_m(1/3)\bmod p$.
Thus $9U_{p-3}\equiv(3/2)\BB_{p-2}(1/3)\bmod p$, proving the
assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{D24}]
Quadratic reciprocity gives $\chi=\eta$. In row 1, $S(1)=1$ and
$g_3(1)=12$. By Theorem~\ref{A} and Proposition~\ref{prime24},
\[
 R(n)\equiv R(1)=\frac{-192}{12}\,\frac{A_p-\eta p}{p^3}
          \equiv-\frac{40}{9}\BB_{p-2}(1/3)\pmod p .
\]
The transfer includes the prime 5 and multipliers at which the
normalizing factorial is divisible by $p$.
\end{proof}

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code} and \path{Reproducibility/R4}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

For Section~\ref{companions24} run \path{python check_close24.py 503}.
The script evaluates the finite table by binomial sums and tests the
two companion corrections above 47. It covers 94 primes in total.
An additional run of \path{weighted.cu} with \path{weighted.py}
on an RTX 3050 checked the row 1 prime specialization at all
$4{,}201$ primes from 5 to $39{,}989$. The independent integer
calculation covers the first 52 primes of that range.
The record \path{weighted.json} includes a digest of the residues.
Only the small table enters the proof.

The routine \texttt{check} of \texttt{verify\_towers\_81.py}
implements the certificate computations of
Section~\ref{algebra} over exact number fields. Its \texttt{branch}
routine executes Lemma~\ref{cert} by rational arithmetic. The
script checks eight branch cases in a larger table and the four denominator laws
for $2\le n\le500$. Run \texttt{check\_branches\_83.py} in the
same directory for an additional branch at 11 and 378 exact multiplier
comparisons, including $n=p,2p$. Within the larger nine-row calculation, take the bases in our table, corresponding in order to indices $1,2,3,4,6$ with one-based indexing. The other parameters play no role here. The scripts use Python 3.10 or
later and SymPy with assertions enabled. The bounded polynomial
tests and the interpolation bounds form part of the proof.
The sampled endpoints are diagnostics. They do not check the
geometric comparison, which is used in the form specified in
Lemma~\ref{comparison}.

The script \texttt{check\_sun27\_82.py} uses SymPy to cancel the
rational certificate in Subsection~\ref{wzpair}. It checks six
arguments per prime from 5 to 43 for the low range, isolated
residue and complete period, and all primes from 5 to 299 for
the prime sum and the Bernoulli conversion.

\paragraph{Independent finite check.}
The accompanying \href{https://github.com/sapinedamo/supercongruences-atlas/tree/main/tools/period_jets}{CUDA and Python programs} check the weighted congruences for multiplier $n=1$ in the larger nine-row test, with $46{,}178$ admissible pairs.
Compile \path{jets84.cu} with NVCC and run
\path{python jets84.py --portable ./jets84} with assertions enabled.
The recorded run used an RTX 3050 Laptop GPU, with the PrimeLabCUDA
2.0.0 sieve checked by trial division. It covered the $5{,}131$
primes from 5 through $49{,}999$. Direct integer binomial sums
independently checked the output through 251. The common receipt
\path{jets84.json} records the ranges, counts and SHA-256 checksum.
These finite tests do not prove the comparison or any uniform claim.

\section{Provenance statement}
ChatGPT and Codex assisted with the derivations, comparison with
prior work, writing and exact computations. This draft awaits
human verification, particularly of the small-prime extensions
and the use of the cited preprints. No formal proof is claimed.

\end{document}